\documentclass[12pt]{amsart}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[a4paper,margin=27mm]{geometry}
\usepackage{microtype}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\hypersetup{pdftitle={A rational threefold with negative total scalar curvature in every Kähler class},pdfauthor={Ching-Hsien Lee}}

\numberwithin{equation}{section}
\theoremstyle{plain}
\newtheorem*{question}{Question}
\newtheorem*{conjecture}{Conjecture}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{definition}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\R}{\mathbb R}
\newcommand{\PP}{\mathbb P}
\newcommand{\OO}{\mathcal O}
\newcommand{\NE}{\overline{\mathrm{NE}}}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\Ric}{Ric}
\allowdisplaybreaks[1]
\title[A rational threefold and scalar curvature]{A rational threefold with negative total scalar curvature in every K\"ahler class}
\author{Ching-Hsien Lee}
\address{Department of Mathematics, Rutgers University, Piscataway, NJ 08854, U.S.A.}
\email{cl1539@math.rutgers.edu}
\date{}

\begin{document}

\begin{abstract}
We construct a smooth rational projective threefold $X$ of Picard number three on which every K\"ahler metric has negative total scalar curvature. Thus the conjecture on positive holomorphic sectional curvature attributed to Yau fails even for rational threefolds. We also answer a question of Campana and Peternell by showing that the closed cones generated on $X$ by complete intersections of very ample divisors and by covering families of irreducible rational curves meet only at the origin.
\end{abstract}

\maketitle

\section{Introduction}

In this paper, we give a rational counterexample to the following conjecture, attributed to Yau by Ni and Zheng \cite[pp.~6--7]{NZ}.

\begin{conjecture}
Every rational or unirational manifold admits a K\"ahler metric of positive holomorphic sectional curvature.
\end{conjecture}

Yau~\cite[p.~27]{Y} asked which rational manifolds admit such metrics and expressed doubt that all do in higher dimensions. Hitchin~\cite{Hi} constructed such metrics on the Hirzebruch surfaces and proved that a compact complex surface admitting one is rational. Zhang~\cite{Z} proved the converse. We show that the conjecture fails even for rational threefolds.

Our threefold also gives a negative answer to a question of Campana and Peternell. Let $V$ be a smooth complex projective variety of dimension $n \geq 2$ and write $N_1(V)_{\R}$ for the real vector space of $1$-cycles modulo numerical equivalence. Denote by $N_{\mathrm{rat}}(V)$ the closed cone in $N_1(V)_{\R}$ generated by the classes of general members of covering families of irreducible rational curves and by $N_{\mathrm{ci}}(V)$ the closed cone generated by products of $n - 1$ very ample divisors.

\begin{question}[{Campana and Peternell \cite[Problem~3.2(3)]{CP}}]
If $V$ is rationally connected, must $N_{\mathrm{rat}}(V)$ and $N_{\mathrm{ci}}(V)$ have a nonzero class in common?
\end{question}

For $V$ Fano, Campana and Peternell \cite[Theorem~3.5]{CP} gave an affirmative answer allowing connected unions of rational curves. Jovinelly, Lehmann and Riedl \cite[Theorem~1.5]{JLR} showed that every rational ray in the interior of the nef cone of curves of a smooth Fano variety is generated by a very free rational curve. By density, $N_{\mathrm{ci}}(V) \subseteq N_{\mathrm{rat}}(V)$ for smooth Fano varieties. On the rational threefold below, the canonical class separates the two cones.

\begin{theorem}\label{main}
There is a smooth rational projective threefold $X$ over $\mathbb C$ of Picard number three such that
\[
    N_{\mathrm{rat}}(X) \cap N_{\mathrm{ci}}(X) = \{0\}.
\]
The canonical divisor has positive degree on every nonzero class in $N_{\mathrm{ci}}(X)$. Moreover,
\begin{equation}\label{mainpos}
    K_X \cdot \alpha \cdot \beta > 0
\end{equation}
for all nonzero nef real divisor classes $\alpha$ and $\beta$ on $X$.
\end{theorem}
\pagebreak[3]

A general member of a covering family of irreducible rational curves has negative canonical degree. Hence $K_X$ is nonpositive on $N_{\mathrm{rat}}(X)$. By Proposition~\ref{minimal}, three is the least possible Picard number for a counterexample to \cite[Problem~3.2(3)]{CP} among smooth rationally connected threefolds.

In view of the Fubini--Study metric on $\PP^1$ and Zhang's theorem for surfaces, the following corollary gives a counterexample to the rational case of the conjecture in the least possible dimension.

\begin{corollary}\label{curvature}
For every K\"ahler form $\omega$ on $X$, with $S_\omega = \tr_\omega\Ric(\omega)$, we have
\begin{equation}\label{scalar}
    \int_X S_\omega\,\omega^3 = 3\int_X \Ric(\omega) \wedge \omega^2 = -6\pi K_X \cdot [\omega]^2 < 0.
\end{equation}
In particular, every K\"ahler metric on $X$ has a complex tangent line of negative holomorphic sectional curvature.
\end{corollary}

\begin{proof}
Since $X$ is rational, $H^{2,0}(X) = 0$, so every K\"ahler class is a real divisor class. Taking $\alpha = \beta = [\omega]$ in \eqref{mainpos} and using $[\Ric(\omega)] = -2\pi c_1(K_X)$ gives \eqref{scalar}. Since the integral is negative, $S_\omega < 0$ at some point of $X$. The average of the holomorphic sectional curvature over the unit sphere in the tangent space there is $S_\omega/6$, so some complex line has negative holomorphic sectional curvature.
\end{proof}

Sha and Wang \cite[Theorem~1.2]{SW} disproved a conjecture of X.~Yang \cite[Conjecture~4.7]{XY2} by constructing smooth uniruled projective varieties of every dimension at least three with negative total scalar curvature in every K\"ahler class. Their threefold $Z$ is an abelian cover of a toric threefold. For the toric variety in \cite[Appendix~A]{SW}, we show in Proposition~\ref{swunirational} that $Z$ is unirational. This suffices to disprove the conjecture recorded by Ni and Zheng. Our argument gives a dominant rational map $\PP^1 \times \PP^2 \dashrightarrow Z$, but does not establish that $Z$ is rational.

Campana and Peternell \cite[Problem~3.8]{CP} asked whether $\kappa(V) = -\infty$ implies the existence of ample divisors $A_1,\ldots,A_{n - 1}$ with
\begin{equation}\label{ample}
    K_V \cdot A_1 \cdots A_{n - 1} < 0.
\end{equation}
For a threefold admitting a $K_V$-negative extremal contraction of fiber type, one can take $A_1 = A_2$ \cite[Proposition~4.9]{DPS}, \cite[Proposition~3.9]{CP}. Peternell \cite[Question~3.5]{P2} asked whether \eqref{ample} holds whenever $K_V$ is not pseudoeffective.

In Proposition~\ref{swmixed} we extend the inequality $K_Z \cdot A^2 > 0$ of Sha and Wang \cite[Proposition~2.8]{SW} to $K_Z \cdot A \cdot B > 0$ for any two ample divisors $A,B$. Since $Z$ is uniruled, it has Kodaira dimension $-\infty$ and $K_Z$ is not pseudoeffective. Thus $Z$ answers both \cite[Problem~3.8]{CP} and \cite[Question~3.5]{P2} negatively.

For Problem~3.2(3) of Campana and Peternell the two threefolds behave differently. On $Z$ the two closed cones meet along a single ray, generated by the square of a big and nef divisor. In Proposition~\ref{swray} we obtain this ray as a limit of rays spanned by very free rational curves of canonical degree $-5$.

The flip in Section~\ref{flipsection} answers the ample-divisor question of Demailly, Peternell and Schneider \cite[Problem~4.12]{DPS} and gives a counterexample to \cite[Proposition~3.11]{CP}. In Section~\ref{descent} we examine the blow-down of the exceptional quadric.

A projective bundle over $X$ gives a counterexample to two conjectures of Peternell \cite[Conjectures~1.2 and~4.12(2)]{P2}. For the negative case of Brown's question on total scalar curvature \cite[Question~7.5]{Br}, we blow up a curve on a quintic surface.

\section{The complete intersection}\label{construction}

Let $Y$ be a smooth projective threefold with a birational morphism to $\PP^3$ and let $H$ be the pullback of a hyperplane. A general line misses the image of the exceptional locus, so $K_Y \cdot H^2 = -4$. We shall construct such a $Y$ and flop a rational curve $C_0$ with $H \cdot C_0 = 1$. On the resulting threefold $X$ the strict transform $H'$ still satisfies $K_X \cdot (H')^2 = -4$, but has degree $-1$ on the flopped curve. This curve and two others will give the inequalities needed to prove \eqref{mainpos}.

We obtain $Y$ by blowing up a line on a complete intersection $B$ in $\PP^3 \times \PP^3$. To make the first projection birational, we take the equations of $B$ to be linear in the coordinates of the second factor. Write $y = [y_0:y_1:y_2:y_3]$ and $z = [z_0:z_1:z_2:z_3]$ for homogeneous coordinates on the two factors. For $i = 1,2$, let $\mathrm{pr}_i$ be the projection onto the $i$-th factor and $H_i$ the pullback of its hyperplane class. For general quadratic forms $Q_1,Q_2,Q_3,R_1,R_2,R_3$ in $y$, define $B$ by
\begin{equation}\label{eqs}
    \begin{aligned}
        z_0 y_3 + z_1 y_0 + z_2 y_1 + z_3 y_2 & = 0, \\
        z_0 y_2 y_0 + \sum_{i = 1}^3 z_i Q_i(y) & = 0, \\
        z_0 y_2 y_1 + \sum_{i = 1}^3 z_i R_i(y) & = 0.
    \end{aligned}
\end{equation}

\begin{lemma}\label{B}
$B$ is a smooth complete intersection of dimension three with second singular cohomology group $H^2(B,\R) = \R H_1 \oplus \R H_2$ and canonical class $K_B = H_1 - H_2$. The first projection $\mathrm{pr}_1|_B$ is birational. Put $e_0 = [1:0:0:0]$. The only irreducible curve contracted by $\mathrm{pr}_2|_B$ is the line
\[
    C = \{([s:t:0:0],e_0) \mid [s:t] \in \PP^1\}.
\]
The normal bundle of $C$ in $B$ splits as
\[
    N_{C/B} \simeq \OO_C(-1) \oplus \OO_C(-2).
\]
\end{lemma}

\begin{proof}
The first equation in \eqref{eqs} defines a smooth hypersurface $D$ in $\PP^3 \times \PP^3$. Put
\[
    V = \operatorname{Span}_{\mathbb C}\{(z_i y_j y_k)|_D \mid 1 \leq i \leq 3,\ 0 \leq j \leq k \leq 3\}
    \subset H^0(D,\OO_D(2,1)).
\]
The base locus of $V$ is the plane $P = (\mathrm{pr}_2|_D)^{-1}(e_0)$ since at each point of $U = D \setminus P$, some $z_i y_j^2$ with $i > 0$ is nonzero. Let $D_2$ and $D_3$ be the divisors on $D$ cut out by the second and third equations of \eqref{eqs}, respectively. Thus $B = D_2 \cap D_3$. Consider the two linear systems
\begin{align*}
    \Lambda_2 & = \PP\bigl(V \oplus \mathbb C \cdot (z_0 y_2 y_0)|_D\bigr), \\
    \Lambda_3 & = \PP\bigl(V \oplus \mathbb C \cdot (z_0 y_2 y_1)|_D\bigr).
\end{align*}
On $\Lambda_2 \setminus \PP(V)$ we may normalize the coefficient of $z_0 y_2 y_0$ to one, and similarly for $z_0 y_2 y_1$ on $\Lambda_3 \setminus \PP(V)$. As $Q_i,R_i$ vary, the two equations therefore range independently over these open subsets. Both systems are base point free on $U$. By Bertini's theorem $D_2 \cap U$ is smooth for general $Q_i$. Applying the theorem to the restriction of $\Lambda_3$ to $D_2 \cap U$ gives the smoothness of $B \cap U$.

Over $e_0$ the equations reduce to $y_3 = y_2 y_0 = y_2 y_1 = 0$. Thus,
\[
    (\mathrm{pr}_2|_B)^{-1}(e_0) = C \sqcup \{([0:0:1:0],e_0)\}.
\]
At every point of $P$ in the chart $z_0 = y_2 = 1$, the Jacobian of \eqref{eqs} with respect to $y_3,y_0,y_1$ is the identity. This proves the smoothness of $B$ at the isolated point and the smoothness of $D_2$ on all of $(D_2 \cap P) \setminus C$. Along $C$ put $y = [s:t:0:0]$ and $z_0 = 1$. The Jacobian in $y_3,y_2,z_1,z_2,z_3$ is
\begin{equation}\label{jacobian}
    J = \begin{pmatrix}
        1 & 0 & s & t & 0 \\
        0 & s & Q_1 & Q_2 & Q_3 \\
        0 & t & R_1 & R_2 & R_3
    \end{pmatrix},
\end{equation}
where the quadrics are restricted to $C$. The maximal minors containing the first two columns are $h_i = sR_i - tQ_i$ for $1 \leq i \leq 3$. Every quadratic form on the line extends to $\PP^3$, and every binary cubic is of the form $sR - tQ$ for binary quadrics $Q,R$. It follows that the map
\[
    \begin{aligned}
        H^0(\PP^3,\OO_{\PP^3}(2))^{\oplus 6}
        & \longrightarrow H^0(C,\OO_C(3))^{\oplus 3}, \\
        (Q_i,R_i)_{i = 1}^3 & \longmapsto (h_1,h_2,h_3)
    \end{aligned}
\]
is surjective. For general $Q_i,R_i$ the $h_i$ are therefore linearly independent and have no common zero. Thus $J$ has rank three along $C$ and its first two rows have rank two. This proves smoothness of $B$ and $D_2$ along $C$. In particular, the three equations cut out a smooth complete intersection of dimension three.

The same matrix gives the exact sequence of normal bundles for $C \subset B \subset \PP^3 \times \PP^3$,
\[
    0 \longrightarrow N_{C/B} \longrightarrow \OO_C(1)^{\oplus 2} \oplus \OO_C^{\oplus 3}
    \xrightarrow{J} \OO_C(1) \oplus \OO_C(2)^{\oplus 2} \longrightarrow 0.
\]
The cokernel of the first two columns of \eqref{jacobian} is $\OO_C(3)$ via $(a,b,c) \mapsto sc - tb$. Projection onto the last three coordinates therefore gives
\[
    0 \longrightarrow N_{C/B} \longrightarrow \OO_C^{\oplus 3}
    \xrightarrow{(h_1,h_2,h_3)} \OO_C(3) \longrightarrow 0.
\]
Since the $h_i$ are linearly independent, $H^0(C,N_{C/B}) = 0$. By the Birkhoff--Grothendieck theorem, we may write $N_{C/B} \simeq \OO_C(a) \oplus \OO_C(b)$ for some integers $a,b < 0$. Taking degrees in the preceding exact sequence gives $a + b = -3$. Hence,
\[
    N_{C/B} \simeq \OO_C(-1) \oplus \OO_C(-2).
\]
We apply the weak Lefschetz theorem first to $D \subset \PP^3 \times \PP^3$, then to $D_2 \subset D$, and finally to $B \subset D_2$. In each case, the restriction is to a smooth very ample divisor of dimension at least three. Hence for $j = 0,2$, the restriction maps
\[
    H^j(\PP^3 \times \PP^3,\R) \longrightarrow H^j(D,\R) \longrightarrow H^j(D_2,\R) \longrightarrow H^j(B,\R)
\]
are isomorphisms. Thus $B$ is connected and $H^2(B,\R) = \R H_1 \oplus \R H_2$. By adjunction,
\[
    K_B = -4H_1 - 4H_2 + (H_1 + H_2) + 2(2H_1 + H_2) = H_1 - H_2.
\]

Being smooth and connected, $B$ is irreducible. For fixed $y \in \PP^3$, the three equations in \eqref{eqs} are linear and homogeneous in $z$. Every fiber of $\mathrm{pr}_1|_B$ is therefore a nonempty projective linear subspace of $\PP^3$. Since $\dim B = 3$, the general fiber is a single reduced point. Hence $\mathrm{pr}_1|_B$ is birational.

Finally, let $\mathcal V = H^0(\PP^3,\OO_{\PP^3}(2))^{\oplus 6}$ be the vector space of ordered sextuples $\mathbf q = (Q_1,Q_2,Q_3,R_1,R_2,R_3)$ of quadratic forms on $\PP^3$. For $z \ne e_0$, let $\Pi_z \subset \PP^3$ be the plane defined by the first equation in \eqref{eqs}. Choose $i > 0$ with $z_i \ne 0$ and normalize $z_i = 1$. The left-hand sides of the last two equations in \eqref{eqs} induce an affine linear map
\[
    \rho_z \colon \mathcal V \longrightarrow H^0(\Pi_z,\OO_{\Pi_z}(2))^{\oplus 2}.
\]
It is surjective since every quadratic form on $\Pi_z$ extends to $\PP^3$ and $Q_i,R_i$ occur in different equations with coefficient one. Changing the representative of $z$ only rescales the pair of forms.

For $d = 1,2$, let $T_d$ be the projective bundle over $\PP^3 \setminus \{e_0\}$ whose fiber over $z$ is $\PP(H^0(\Pi_z,\OO_{\Pi_z}(d)))$. Thus $\dim T_1 = 5$ and $\dim T_2 = 8$. Consider the incidence variety
\[
    I_d = \bigl\{(\mathbf q,z,[F]) \in \mathcal V \times T_d
    \mid \text{both components of } \rho_z(\mathbf q)
    \text{ are divisible by } F\bigr\}.
\]
For fixed $(z,[F]) \in T_d$, the quadratic forms divisible by $F$ constitute the subspace
\[
    F \cdot H^0(\Pi_z,\OO_{\Pi_z}(2 - d))
    \subset H^0(\Pi_z,\OO_{\Pi_z}(2)),
\]
of codimension three if $d = 1$ and five if $d = 2$. By the surjectivity of $\rho_z$, the fibers of the projections $I_1 \to T_1$ and $I_2 \to T_2$ are affine spaces of dimensions $54$ and $50$, respectively. Hence,
\begin{align*}
    \dim I_1 & = 54 + 5 = 59, \\
    \dim I_2 & = 50 + 8 = 58.
\end{align*}
Since $\dim \mathcal V = 60$, neither projection $I_d \to \mathcal V$ is dominant. If the fiber of $\mathrm{pr}_2|_B$ over some $z \ne e_0$ is positive-dimensional, the two quadratic forms on $\Pi_z$ have a common factor of degree one or two. The corresponding sextuple of quadrics therefore lies in the image of one of these projections. It follows that for general $Q_i,R_i$ every fiber away from $e_0$ is finite. Since the fiber over $e_0$ consists of $C$ and an isolated point, $C$ is the only irreducible curve contracted by $\mathrm{pr}_2|_B$.
\end{proof}

\section{The flop}\label{flop}

Let $\pi \colon Y \to B$ be the blow-up of $B$ along $C$, with exceptional divisor $E$. Our projective bundles parametrize lines. By Lemma~\ref{B},
\[
    E = \PP(N_{C/B}) \simeq \PP\bigl(\OO_C(-1) \oplus \OO_C(-2)\bigr) \simeq \mathbb F_1.
\]
We use $H_1,H_2$ also for their pullbacks. The divisor $H$ of Section~\ref{construction} is $H_1$ on $Y$. Denote by $C_0$ the negative section of $E$ and by $f$ a fiber of the ruling $\pi|_E \colon E \to C$. The section $C_0$ corresponds to the summand $\OO_C(-1)$ of $N_{C/B}$. The tautological line bundle $\OO_E(E) \simeq \OO_{\PP(N_{C/B})}(-1)$ has degree $-1$ on both $C_0$ and $f$. Using $K_Y = \pi^*K_B + E$ and $(\pi^*K_B)|_E = f$, we obtain
\begin{align*}
    E|_E & = -C_0 - 2f, \\
    K_Y|_E & = -C_0 - f.
\end{align*}
In particular, $K_Y \cdot C_0 = 0$. The inclusions $C_0 \subset E \subset Y$ give the exact sequence of normal bundles
\[
    0 \longrightarrow N_{C_0/E} \longrightarrow N_{C_0/Y} \longrightarrow N_{E/Y}|_{C_0} \longrightarrow 0.
\]
Since $C_0^2 = E \cdot C_0 = -1$, we have $N_{C_0/E} \simeq N_{E/Y}|_{C_0} \simeq \OO_{C_0}(-1)$. The sequence splits since $H^1(C_0,\OO_{C_0}) = 0$. We thus obtain an isomorphism
\[
    N_{C_0/Y} \simeq N_{C_0/E} \oplus N_{E/Y}|_{C_0} \simeq \OO_{C_0}(-1) \oplus \OO_{C_0}(-1).
\]
Let $p \colon W \to Y$ be the blow-up of $Y$ along $C_0$. Using this splitting, identify the exceptional divisor $G = \PP(N_{C_0/Y})$ with $\PP^1 \times C_0$. Denote the two projections of $G$ by $g_1,g_2$, respectively, so that $g_2 = p|_G$. Write $\OO_G(a,b) = g_1^*\OO_{\PP^1}(a) \otimes g_2^*\OO_{C_0}(b)$. Then
\[
    \OO_G(G) \simeq \OO_{\PP(N_{C_0/Y})}(-1) \simeq \OO_G(-1,-1).
\]
Let $E'$ be the strict transform of $E$ under $p$. We identify $E'$ with $E$ via $p|_{E'}$. Its negative section
\[
    f_1 = E' \cap G = \PP(N_{C_0/E}) = \{[1:0]\} \times C_0
\]
is a fiber of $g_1$. Let $f_2$ be a fiber of $g_2$ and $f'$ a fiber of the ruling $(\pi \circ p)|_{E'} \colon E' \to C$. Since $G|_{E'} = f_1$, we have $G \cdot f' = 1$.

\begin{proposition}\label{projective}
There exist a smooth projective threefold $X$ and a birational morphism $q \colon W \to X$ contracting precisely the fibers of $g_1$. The morphism $q$ is the blow-up of a smooth rational curve $C_0^+ = q(G)$ and satisfies $q^*K_X = p^*K_Y$. The birational map $q \circ p^{-1} \colon Y \dashrightarrow X$ is the Atiyah flop of $C_0$.
\end{proposition}

\begin{proof}
Let $h = (\mathrm{pr}_2|_B) \circ \pi \circ p \colon W \to \PP^3$. By Lemma~\ref{B}, every curve contracted by $h$ lies in $G$ or $E'$. The cone of curves of $G$ is generated by $f_1,f_2$ and that of $E'$ by $f_1,f'$. Hence the closed relative cone of curves is
\[
    \NE(W/\PP^3) = \R_{\geq 0}[f_1] + \R_{\geq 0}[f_2] + \R_{\geq 0}[f'].
\]
Using the intersection numbers above, we obtain
\begin{equation}\label{table}
    \begin{array}{c|rrr}
        & f_1 & f_2 & f' \\
        \hline
        H_1 & 1 & 0 & 0 \\
        -p^*K_Y & 0 & 0 & 1 \\
        G & -1 & -1 & 1 \\
        K_W & -1 & -1 & 0
    \end{array}.
\end{equation}
By \eqref{table} the three curve classes are independent. Thus $\R_{\geq 0}[f_1]$ is an extremal ray and the face spanned by $[f_1]$ and $[f_2]$ is cut out by the hyperplane $(-p^*K_Y)^\perp$. Both are $K_W$-negative. The contraction theorem \cite[Theorem~3.25(3)]{KM} gives their contractions $q \colon W \to X$ and $\sigma \colon W \to S$, respectively. The targets $X$ and $S$ are projective over $\PP^3$, hence projective.

Every curve contracted by $q$ or $\sigma$ has negative intersection with $G$ and hence lies in $G$. The morphism $\sigma$ contracts $G$ to a point, whereas $q$ contracts precisely the fibers of $g_1$. Thus $q$ is a $K_W$-negative elementary divisorial contraction with exceptional divisor $G$ and center $C_0^+ = q(G)$. By \cite[(3.3.1) and (3.4.1)]{M}, both $X$ and $C_0^+$ are smooth and $q$ is the blow-up of $X$ along $C_0^+$. Since $f_2$ meets each fiber of $q|_G$ transversely in one point, $q$ maps $f_2$ isomorphically onto $C_0^+$. Both blow-ups have smooth centers of codimension two and exceptional divisor $G$. Hence
\[
    q^*K_X = K_W - G = p^*K_Y.
\]

Since $\sigma$ is constant on the fibers of $p$ and $q$, it descends to morphisms $\varphi \colon Y \to S$ and $\varphi' \colon X \to S$. These are small contractions of $C_0$ and $C_0^+$, respectively. Both curves have canonical degree zero, since $K_Y \cdot C_0 = 0$ and $K_X \cdot C_0^+ = p^*K_Y \cdot f_2 = 0$.

Let $H_1'$ be the strict transform of $H_1$ on $X$. The difference $q^*H_1' - p^*H_1$ is supported on $G$. Intersecting first with $f_1$ and then with $f_2$ gives
\begin{align*}
    q^*H_1' & = p^*H_1 + G, \\
    H_1' \cdot C_0^+ & = -1.
\end{align*}
Since $H_1 \cdot C_0 = 1$, the divisors $H_1$ and $-H_1'$ are ample over $S$ on $Y$ and $X$, respectively. Thus $q \circ p^{-1}$ is the Atiyah flop of $C_0$ \cite[Definition~6.10]{KM}.
\end{proof}

\section{The canonical intersection form}\label{intersections}

\begin{proof}[Proof of Theorem~\ref{main}]
The threefold $X$ is smooth and projective by Proposition~\ref{projective}. It is rational since all the maps in
\[
    \PP^3 \xleftarrow{\mathrm{pr}_1|_B} B \xleftarrow{\pi} Y \xleftarrow{p} W \xrightarrow{q} X
\]
are birational. Applying the cohomology formula for blow-ups \cite[Theorem~7.31]{V} to $p$ and $q$, we obtain
\[
    H^2(W,\R) = p^*H^2(Y,\R) \oplus \R G = q^*H^2(X,\R) \oplus \R G.
\]
Since $p_*p^* = \mathrm{id}$ and $p_*G = 0$, we have $\ker p_* = \R G$. Thus $p_*q^*$ is injective and hence an isomorphism by equality of dimensions. Applying the same formula to $\pi$ and using Lemma~\ref{B}, we obtain
\[
    p_*q^* \colon H^2(X,\R) \xrightarrow{\sim} H^2(Y,\R) = \R H_1 \oplus \R H_2 \oplus \R E.
\]
In particular, $H^2(X,\R)$ is spanned by divisor classes and $\rho(X) = 3$.

For $\alpha \in H^2(X,\R)$, write $\alpha_Y = p_*q^*\alpha = \pi^*A - \lambda E$, where $A = bH_2 - rH_1$. The difference $q^*\alpha - p^*\alpha_Y$ is a multiple of $G$. Intersecting with $f_1$ and using $\alpha_Y \cdot C_0 = \lambda - r$, we get
\[
    q^*\alpha = p^*\alpha_Y + (\lambda - r)G.
\]
Applying $q_*$ gives $\alpha = q_*p^*\alpha_Y$. The term in $G$ makes no contribution to the canonical intersection form. Indeed, $q^*K_X = p^*K_Y$ restricts trivially to $G$ since $K_Y \cdot C_0 = 0$. Hence $K_X \cdot \alpha^2 = K_Y \cdot \alpha_Y^2$.

Since $B$ is a complete intersection of three hypersurfaces of bidegrees $(1,1),(2,1),(2,1)$ in $\PP^3 \times \PP^3$, its cohomology class is
\[
    [B] = (H_1 + H_2)(2H_1 + H_2)^2.
\]
Hence the intersection numbers on $B$ are
\begin{equation}\label{cubic}
    (H_1^3,H_1^2 H_2,H_1 H_2^2,H_2^3) = (1,5,8,4).
\end{equation}
In particular, $K_X \cdot (H_1')^2 = K_B \cdot H_1^2 = -4$. More generally, using $\pi_*(E^2) = -[C]$, $E^3 = 3$ and $K_B \cdot C = 1$, we find
\begin{align*}
    K_X \cdot \alpha^2
    & = (\pi^*K_B + E) \cdot (\pi^*A - \lambda E)^2 \\
    & = K_B \cdot A^2 + 2\lambda A \cdot C + 2\lambda^2 \\
    & = 4b^2 + 6br - 4r^2 - 2r\lambda + 2\lambda^2.
\end{align*}
Let $h_X \colon X \to \PP^3$ be the morphism induced by $h$ and write $H_2$ for the pullback of the hyperplane class by $h_X$. Both $C_0^+$ and $q(f')$ lie over $e_0$. Let $\Gamma$ be the inverse image cycle of a general line in $\PP^3$. The line misses $e_0$, so we can compute $\alpha \cdot \Gamma$ on $B$ as $A \cdot H_2^2$. In particular, $H_2^3 = 4$ on $X$. By \eqref{table} and \eqref{cubic},
\begin{equation}\label{tests}
    \begin{aligned}
        d_1 & = \alpha \cdot C_0^+ = r - \lambda, \\
        d_2 & = \alpha \cdot q_*(f') = 2\lambda - r, \\
        d_3 & = \alpha \cdot \Gamma/4 = b - 2r.
    \end{aligned}
\end{equation}
These are coordinates on $H^2(X,\R)$ since $\lambda = d_1 + d_2$, $r = 2d_1 + d_2$ and $b = 2r + d_3$.

For a second class $\beta \in H^2(X,\R)$ denote the corresponding coordinates by $d_1',d_2',d_3'$. Polarization gives
\begin{equation}\label{key}
    K_X \cdot \alpha \cdot \beta =
    \begin{pmatrix} d_1 & d_2 & d_3 \end{pmatrix}
    \begin{pmatrix}
        94 & 47 & 22 \\
        47 & 24 & 11 \\
        22 & 11 & 4
    \end{pmatrix}
    \begin{pmatrix} d_1' \\ d_2' \\ d_3' \end{pmatrix}.
\end{equation}
For nonzero nef classes $\alpha,\beta$, \eqref{tests} shows that the products $d_i d_j'$ are nonnegative and at least one is positive. Since all the entries of the matrix in \eqref{key} are positive, this proves \eqref{mainpos}.

To pass to the closed cone, fix an ample divisor $L$ on $X$. In the coordinates \eqref{tests}, the matrix of the form
\[
    (\alpha,\beta) \longmapsto (K_X - \varepsilon L) \cdot \alpha \cdot \beta
\]
still has positive entries for all sufficiently small $\varepsilon > 0$. For any such $\varepsilon$ the inequality $K_X \cdot \gamma \geq \varepsilon L \cdot \gamma$ holds on the generators of $N_{\mathrm{ci}}(X)$ and hence on the closed cone. By Kleiman's criterion, $L \cdot \gamma > 0$ for every nonzero $\gamma$ in this cone.

On a smooth projective variety $V$ let $C_t$ be a general member of a covering family of irreducible rational curves, with normalization $\nu \colon \PP^1 \to V$. By \cite[Proposition~1.1(2)]{KMM}, $\nu^*T_V$ is generated by global sections. All its summands therefore have nonnegative degree, and the differential $\OO_{\PP^1}(2) \to \nu^*T_V$ is nonzero. It follows that
\[
    -K_V \cdot C_t = \deg \nu^*T_V \geq 2.
\]
Thus $K_X$ is nonpositive on $N_{\mathrm{rat}}(X)$, so the two cones meet only at the origin. Since $X$ is rational, it admits such a covering family. Every effective divisor has nonnegative degree on its general member, so $K_X$ is not pseudoeffective.
\end{proof}

\begin{remark}
By \eqref{mainpos}, the canonical bundle of $X$ is generically nef in the sense of \cite[Definition~2.1]{P2}, although it is not pseudoeffective. Campana and Peternell \cite[Problem~3.8]{CP} also asked whether \eqref{ample} holds if the divisors are only required to be big. On $X$ we may take both divisors equal to $H_1'$. Indeed, the flop is an isomorphism in codimension one, so $H_1'$ and $H_1$ have the same spaces of sections in every degree. Thus $H_1'$ is big, and we have seen that $K_X \cdot (H_1')^2 = -4$.
\end{remark}

\begin{remark}\label{sharp}
For a K\"ahler class $\alpha$, all three coordinates in \eqref{tests} are positive. Since $H_2$ is nef and $H_2^3 = 4$, keeping only the bottom right entry of \eqref{key} and applying the Khovanskii--Teissier inequality gives
\[
    K_X \cdot \alpha^2 > 4d_3^2 = \frac{(H_2^2 \cdot \alpha)^2}{4} \geq \sqrt[3]{4}\,(\alpha^3)^{2/3}.
\]
Combining this inequality with \eqref{scalar}, we obtain
\[
    \frac{\int_X S_\omega\,\omega^3}{\bigl(\int_X \omega^3\bigr)^{2/3}} < -6\pi\sqrt[3]{4}
\]
for every K\"ahler form $\omega$ on $X$. The class $H_2$ has coordinates $(0,0,1)$, so $K_X \cdot H_2^2 = H_2^3 = 4$. Approximating $H_2$ by K\"ahler classes gives
\begin{equation}\label{sup}
    \sup_\omega \frac{\int_X S_\omega\,\omega^3}{\bigl(\int_X \omega^3\bigr)^{2/3}} = -6\pi\sqrt[3]{4}.
\end{equation}
\end{remark}

\section{The Picard number}\label{picard}

\begin{proposition}\label{minimal}
Let $V$ be a smooth uniruled complex projective threefold with $\rho(V) \leq 2$. Then
\[
    N_{\mathrm{rat}}(V) \cap N_{\mathrm{ci}}(V) \ne \{0\}.
\]
Moreover, there is an ample divisor $A$ on $V$ with $K_V \cdot A^2 < 0$.
\end{proposition}

\begin{proof}
Let $C_t$ be a general member of a covering family of irreducible rational curves on $V$. By the proof of Theorem~\ref{main}, $K_V \cdot C_t < 0$. If $\rho(V) = 1$, the class of $C_t$ spans the same ray as the square of any ample divisor.

Suppose $\rho(V) = 2$ and let $\psi \colon V \to V'$ be the contraction of a $K_V$-negative extremal ray. Then $\rho(V') = 1$ by \cite[Theorem~3.7 and Corollary~3.17]{KM}. Let $P$ be the pullback of a very ample divisor $H$ on $V'$ and fix an ample divisor $L$ on $V$. Put $r = \dim V'$ and
\[
    \gamma =
    \begin{cases}
        P \cdot L & \text{if } r = 1, \\
        P^2 & \text{if } r = 2 \text{ or } 3.
    \end{cases}
\]
We claim that $\gamma$ spans the ray of a free rational curve. A rational curve in the smooth locus is free if the tangent bundle pulls back to a globally generated bundle on its normalization. The evaluation map is then smooth along the curve, so its deformations cover an open set.

For $r \leq 2$, the class $\gamma = P^r L^{2 - r}$ spans the contracted ray since $P \cdot \gamma = 0$ and $L \cdot \gamma > 0$. A general fiber $F$ is smooth and Fano. Take a free rational curve on $F$ with normalization $\nu \colon \PP^1 \to F$ \cite[Theorem~1.5]{JLR}. The sequence
\[
    0 \longrightarrow \nu^*T_F \longrightarrow \nu^*T_V \longrightarrow \OO_{\PP^1}^{\oplus r} \longrightarrow 0
\]
splits since $H^1(\PP^1,\nu^*T_F) = 0$. Hence the curve is free on $V$.

Suppose $\psi$ is birational. By Mori's classification \cite[Theorems~3.3 and~3.5]{M}, the exceptional locus is a prime divisor $D$ of negative degree on the contracted ray. The classes of $P$ and $D$ are independent, so we may write $K_V \equiv aP + bD$. Intersecting with a contracted curve gives $b > 0$. Since a general $C_t$ is not contained in $D$, we have $P \cdot C_t > 0$ and $aP \cdot C_t \leq K_V \cdot C_t < 0$. Thus $a < 0$. As $\dim \psi(D) \leq 1$, we have $D \cdot P^2 = 0$ and
\[
    K_{V'} \cdot H^2 = K_V \cdot P^2 = aP^3 < 0.
\]
Since $V'$ has terminal singularities \cite[Corollary~3.43]{KM} and Picard number one, the inequality shows that $V'$ is Fano. By \cite[Theorem~5.6]{JLR} there is a very free rational curve in its smooth locus. A general deformation misses $\psi(D)$ since this center has codimension at least two. The strict transform is free on $V$ and disjoint from $D$. Its class and $P^2$ lie in the one-dimensional space $D^\perp$ and both have positive degree against $P$, proving the claim.

Following \cite[Propositions~3.9 and~3.10]{CP}, take $A = mP + L$ for positive integers $m$. These divisors are ample. If $r = 1$, then $P^2 = 0$ and $A^2/(2m)$ tends to $\gamma$ as $m$ tends to infinity. Otherwise $A^2/m^2$ tends to $\gamma$. Thus $\gamma \in N_{\mathrm{ci}}(V)$. By the claim, $\gamma \in N_{\mathrm{rat}}(V)$ and $K_V \cdot \gamma < 0$. Hence $K_V \cdot A^2 < 0$ for all sufficiently large $m$.
\end{proof}

\section{A flip of rational threefolds}\label{flipsection}

Demailly, Peternell and Schneider \cite[Problem~4.12]{DPS} ask whether, for a flip $T \dashrightarrow B$ of projective threefolds with terminal singularities, the existence of an ample divisor $A$ on $B$ with $K_B \cdot A^2 < 0$ implies the existence of such a divisor on $T$.

A negative answer already follows from the threefold of Sha and Wang \cite[Theorem~1.2]{SW}. Indeed, its canonical divisor is not pseudoeffective. Run the threefold minimal model program to obtain a Mori fiber space \cite{KM}. On the last model there is an ample divisor of negative canonical degree on its square by \cite[Proposition~3.9]{CP}. By \cite[Proposition~3.10]{CP} this property passes from the target of a divisorial contraction to its source. Since the initial threefold has no such divisor, the first step at which the property holds on the target and fails on the source must be a flip.

In our construction we can exhibit the flip and compute the change in the canonical degree of the square of any divisor. This also allows us to examine the implication in \cite[Proposition~3.11]{CP}, which concerns a divisor and its strict transform.

\begin{proposition}\label{explicitflip}
There is a flip $T \dashrightarrow B$ from a rational projective $\mathbb Q$-factorial terminal threefold $T$ of Picard number two to the smooth threefold of Lemma~\ref{B}. We have $K_T \cdot P^2 > 0$ for every ample divisor $P$ on $T$, while $K_B \cdot (H_1 + H_2)^2 = -6$. For a Cartier divisor $A$ on $B$ with strict transform $A_T$ on $T$,
\begin{equation}\label{change}
    K_T \cdot A_T^2 = K_B \cdot A^2 - \frac{(A \cdot C)^2}{2}.
\end{equation}
\end{proposition}

\begin{proof}
Let $R$ be the normalization of $\PP^3$ in the function field of $B$ under the second projection. Since $h_X$ and $\mathrm{pr}_2|_B$ agree on the common open set, their Stein factorizations give birational morphisms $X \to R$ and $B \to R$. The latter contracts only $C$.

Put $D = q(E')$ and $c = q(f')$. Since $E' \cap G = f_1$ is contracted by $q$, the surface $D$ meets $C_0^+$ in one point. Thus $q^*D = E' = p^*E - G$. From \eqref{table} and $q^*K_X = p^*K_Y$ we obtain
\[
    \begin{array}{c|rr}
        & c & C_0^+ \\
        \hline
        K_X & -1 & 0 \\
        D & -2 & 1
    \end{array}.
\]
The pushforwards of $[f']$ and $[f_2]$ generate $\NE(X/R)$, since $q$ contracts $f_1$. The table shows that these two classes are independent.

Contract the $K_X$-negative ray of $c$ over $R$ and denote the contraction by $r \colon X \to T$. Every contracted curve has negative degree against $D$ and hence lies in $D$. Conversely, the images of the ruling fibers of $E'$ cover $D$ and pass through $q(f_1)$. Thus $r$ contracts $D$ to a point. By the contraction theorem and the properties of divisorial contractions \cite[Chapter~3]{KM}, $T$ is projective, $\mathbb Q$-factorial and terminal, with $\rho(T) = 2$. Intersecting with $c$ gives
\begin{equation}\label{discrepancy}
    K_X = r^*K_T + \tfrac12 D.
\end{equation}
The exceptional locus of $X \to R$ is $D \cup C_0^+$. Hence $T \to R$ is small and contracts just the curve $\overline C = r(C_0^+)$. By \eqref{discrepancy}, $K_T \cdot \overline C = -1/2$, while $K_B \cdot C = 1$. Both contractions have relative Picard number one, so $T \dashrightarrow B$ is a flip. Since the discrepancy is $1/2$, Mori's classification \cite[Section~3]{M} identifies $r(D)$ as a point of type $\tfrac12(1,1,1)$. This is the Francia flip described in \cite[Proposition~2.1(4)]{Ta}.

For every ample divisor $P$ on $T$, the pullback $r^*P$ is nef and nonzero. Since $r(D)$ is a point, \eqref{mainpos} gives
\[
    K_T \cdot P^2 = K_X \cdot (r^*P)^2 > 0.
\]
The assertion about the very ample divisor $H_1 + H_2$ follows from \eqref{cubic}.

Let $A_X$ be the transform on $X$ of $\pi^*A$ and put $a = A \cdot C$. As in Section~\ref{intersections},
\begin{align*}
    q^*A_X & = p^*\pi^*A + aG, \\
    K_X \cdot A_X^2 & = K_Y \cdot (\pi^*A)^2 = K_B \cdot A^2.
\end{align*}
On $E' \simeq E$ the first equality restricts numerically to $a(f + C_0)$. It follows that
\[
    D \cdot A_X^2 = E' \cdot (q^*A_X)^2 = a^2(f + C_0)^2 = a^2.
\]
As $A_X - r^*A_T$ is supported on $D$ and $r^*K_T$ is numerically trivial on $D$, we conclude that
\[
    K_T \cdot A_T^2 = r^*K_T \cdot A_X^2
    = K_X \cdot A_X^2 - \tfrac12 D \cdot A_X^2.
\]
This proves \eqref{change}.
\end{proof}

\begin{remark}\label{cpprop}
In the notation of Proposition~\ref{explicitflip}, Campana and Peternell \cite[Proposition~3.11, p.~72]{CP} assert that if $A$ is effective and $A^2$ belongs to $\NE(T)$, then
\[
    K_T \cdot A_T^2 < 0 \Longrightarrow K_B \cdot A^2 < 0.
\]
Here we identify the numerical spaces of curves by duality with strict transform of divisors. In the following example the class $A^2$ is represented by a curve lying in the common open set.

Take $A$ in the very ample system $|22H_1 + 45H_2|$. Two general members meet in a curve $\Gamma$ disjoint from $C$, since the second member can avoid the finitely many points where the first meets $C$. Its transform $\Gamma_T$ has the same degrees against corresponding divisors. In particular $[\Gamma_T]$ represents $A^2$ on $T$. By \eqref{cubic} and \eqref{change},
\begin{align*}
    K_B \cdot A^2 & = -4 \cdot 22^2 - 6 \cdot 22 \cdot 45 + 4 \cdot 45^2 = 224, \\
    K_T \cdot A_T^2 & = 224 - 22^2/2 = -18.
\end{align*}
One may replace $A$ by a multiple to make $A_T$ Cartier.

The inequality $(*)$ in the proof on p.~72 holds with equality for $\Gamma_T$ and $\Gamma$. The difficulty is the contribution of the exceptional curve. The cycles $A_T^2$ and $[\Gamma_T]$ agree in the Chow group off $\overline C$. By localization their difference is a rational multiple of $[\overline C]$. Intersecting with $K_T$ determines the multiple and gives
\[
    A_T^2 = [\Gamma_T] + 484[\overline C].
\]
Thus $A_T^2$ is also effective. The last term has canonical degree $-242$, which accounts for the change of sign.
\end{remark}

\begin{remark}
The weaker question about ample $1$-flags in \cite[Problem~4.12]{DPS} has an affirmative answer for this flip. Write $P$ for the transform of $H_1$ on $T$ and retain $H_2$ for the pullback from $\PP^3$. Polarizing \eqref{change} gives $K_T \cdot P \cdot H_2 = -3$. For a fixed very ample divisor $L$ on $T$ and $m$ sufficiently large, a general surface $S \in |mH_2 + L|$ is smooth, misses the singular locus and satisfies $K_T \cdot P \cdot S < 0$. A sufficiently divisible multiple of $P$ is generated off $\overline C$, so its restriction to $S$ has at most finitely many base points. Thus $P|_S$ is nef. For small rational $\varepsilon > 0$, a general member $\Gamma$ of a sufficiently divisible multiple of $(P + \varepsilon L)|_S$ is an ample curve on $S$ with $K_T \cdot \Gamma < 0$. This gives the required flag $\Gamma \subset S \subset T$.
\end{remark}

\section{The blow-down of the exceptional quadric}\label{descent}

Recall the two blow-ups $Y \xleftarrow{p} W \xrightarrow{q} X$. By \eqref{cubic} and the projection formula,
\[
    K_W \cdot (p^*H_1)^2 = K_Y \cdot H_1^2 = K_B \cdot H_1^2 = -4.
\]
Fix an ample divisor $L$ on $W$. Since $p^*H_1$ is nef, $A = mp^*H_1 + L$ is ample and satisfies $K_W \cdot A^2 < 0$ for all sufficiently large integers $m$. By Theorem~\ref{main} there is no such ample divisor on $X$.

In Chapter~2 of his dissertation, R\u{a}sdeaconu \cite[Theorem~A, p.~28]{R} asserts that every smooth rationally connected projective threefold $V$ admits an ample divisor $A$ with $K_V \cdot A^2 < 0$. Since $X$ is rational, it gives a counterexample. The obstruction to the proposed proof occurs in the blow-down of $G$ by $q$.

By Proposition~\ref{projective}, the two rulings of $G$ admit projective contractions. Under the identification $G \simeq C_0^+ \times C_0$, the projections are $g_1 = q|_G$ and $g_2 = p|_G$. Since $\OO_G(-G) \simeq \OO_G(1,1)$, we have
\[
    N_{C_0^+/X}^{\vee} \simeq (g_1)_*\OO_G(-G) \simeq \OO_{C_0^+}(1)^{\oplus 2}.
\]
Thus $q$ satisfies the hypotheses of \cite[Proposition~2.49]{R}. The example contradicts that proposition and \cite[Conjecture~2.26]{R}. Since $K_X \cdot C_0^+ = 0$, it also answers \cite[Question~2.27]{R} negatively.

To see where the proof of \cite[Lemma~2.50]{R} fails, let $A$ be any ample divisor on $W$ with $K_W \cdot A^2 < 0$. Write $\OO_G(A) \simeq \OO_G(d,e)$. Since $f_i$ is a fiber of $g_i$ for $i = 1,2$, we have $d = A \cdot f_2$ and $e = A \cdot f_1$. We claim that $d < e$.

Put $A_X = q_*A$. Intersecting $q^*A_X - A$ with $f_1$ and then with $f_2$ gives
\begin{align*}
    q^*A_X & = A + eG, \\
    A_X \cdot C_0^+ & = d - e.
\end{align*}
The strict transform of every irreducible curve on $X$ other than $C_0^+$ has positive degree against $A + eG$. If $d \geq e$, then $A_X$ is therefore nef. Since $q^*K_X$ is numerically trivial on $G$, we obtain
\[
    K_X \cdot A_X^2 = (K_W - G) \cdot A^2 = K_W \cdot A^2 - 2de < 0,
\]
contrary to \eqref{mainpos}.

In the deformation to the normal cone of $C_0^+$, the central fiber is the union of $W$ and the projective bundle
\[
    \pi_P \colon P = \PP_{C_0^+}\bigl(\OO_{C_0^+} \oplus N_{C_0^+/X}\bigr) \longrightarrow C_0^+
\]
along $G = \PP_{C_0^+}(N_{C_0^+/X})$. The difficulty arises just after (2.23) on p.~71 of \cite{R}. Since $\pi_P|_G = g_1$ and $\OO_P(1)|_G \simeq \OO_G(1,1)$, we have
\[
    \left(\pi_P^*\OO_{C_0^+}(a) \otimes \OO_P(b)\right)|_G \simeq \OO_G(a + b,b).
\]
To glue this line bundle to $\OO_W(A)$ as in \cite[(2.24)]{R}, one must have $b = e$ and $a = d - e$. Ampleness on $G$ gives $a + b > 0$ and $b > 0$. On the section of $\pi_P$ defined by the trivial summand the degree is $a = d - e < 0$. Thus the line bundle on the central fiber is not ample.

R\u{a}sdeaconu's later manuscript \cite[Question~0.2]{R09} asks for an ample divisor, so $X$ gives a negative answer. Theorem~A of that manuscript is conditional, and the property defined on p.~3 requires only a Cartier divisor. The strict transform $H_1'$ satisfies this weaker requirement since $K_X \cdot (H_1')^2 = -4$. In \cite[Remark~1.7 and Theorem~1.8]{RS} the author explicitly singles out the case of a rational curve with normal bundle $\OO(-1)^{\oplus 2}$ as a possible exception to descent for ample divisors. The blow-up $q$ realizes this exception.

\section{Generic ampleness of the tangent bundle}\label{tangent}

Let $V$ be a smooth projective variety of dimension $n$ and $A_1,\ldots,A_{n - 1}$ ample divisors on $V$. A vector bundle on $V$ is generically ample with respect to this polarization if its restriction to a general curve cut out by sufficiently large multiples of the $A_i$ is ample. Generic nefness is defined in the same way \cite[Definition~2.3]{CP}, \cite[Definition~2.1]{P2}.

Campana and Peternell \cite[Problem~2.10]{CP} ask whether every rationally connected manifold admits an ample polarization for which its tangent bundle is generically ample. They also consider big divisors and free families of curves. We consider only the question about ample polarizations.

\begin{corollary}\label{generic}
Neither $T_X$ nor $T_Z$ is generically nef with respect to any ample polarization, where $Z$ is the threefold of Sha and Wang in Appendix~\ref{sw}.
\end{corollary}

\begin{proof}
Both threefolds are rationally connected, since $X$ is rational and $Z$ is unirational by Proposition~\ref{swunirational}. For $V = X$ or $Z$ and a general curve $\Gamma$ cut out by large multiples $mA,nB$ of ample divisors, we have
\[
    \deg(T_V|_\Gamma) = -mn K_V \cdot A \cdot B < 0
\]
by Theorem~\ref{main} and Proposition~\ref{swmixed}, respectively.
\end{proof}

Peternell \cite[Conjecture~1.2]{P2} asks for at least one such polarization and suggests adding the hypothesis that $-K_V$ be pseudoeffective. In \cite[Conjecture~4.12(2)]{P2} he imposes this hypothesis and asks for generic ampleness with respect to every polarization, in the sense of \cite[Definition~2.1(2)]{P2}. Neither $-K_X$ nor $-K_Z$ is pseudoeffective. Passing to a projective bundle gives counterexamples to both conjectures. If $-K_V$ is nef, Ou \cite{Ou} proved that $T_V$ is generically nef.

\begin{proposition}\label{bundle}
There is a smooth rational projective fourfold $V$ with $-K_V$ big such that $T_V$ is not generically nef with respect to any ample polarization. In dimension five one can require in addition that $|-K_V|$ have no fixed divisor.
\end{proposition}

\begin{proof}
Choose a very ample divisor $L$ on $X$ such that $L - K_X$ and $L - 2K_X$ are very ample. For $k = 1,2$ let
\[
    \pi \colon V = \PP_X\bigl(\OO_X \oplus \OO_X(-L)^{\oplus k}\bigr) \longrightarrow X
\]
and put $\xi = c_1(\OO_V(1))$. For the construction with $k = 1$ and big anticanonical divisor see Lehmann, Sengupta and Tanimoto \cite[p.~1401]{LST}. The bundle is trivial over a dense open subset of $X$, so $V$ is rational.

The $k$ projections onto the summands $\OO_X(-L)$ give sections of $\OO_V(1) \otimes \pi^*\OO_X(-L)$ whose common zero locus is the section corresponding to $\OO_X$. It has codimension $k$. The formula for the canonical class gives
\begin{align*}
    -K_V & = (k + 1)(\xi - \pi^*L) + \pi^*(L - K_X), \\
    -2K_V & = (2k + 1)(\xi - \pi^*L) + \xi + \pi^*(L - 2K_X).
\end{align*}
The first equality shows that $|-K_V|$ has no fixed divisor if $k = 2$. In the second equality the last two terms together give a very ample divisor. Indeed, the dual of the defining bundle is globally generated, so $V$ embeds over $X$ in $X \times \PP^N$ with $\xi$ the hyperplane class from $\PP^N$. Thus $-K_V$ is big in both cases.

Write $k + 2$ ample divisors on $V$ as $A_i = a_i \xi + \pi^*B_i$. Restriction to a fiber gives $a_i > 0$. On the section corresponding to $\OO_X$ the class $\xi$ vanishes, so $B_i$ is ample. For $0 \leq j \leq 2$ the projective bundle formula gives
\[
    \pi_*(\xi^{k + j}) = \binom{k + j - 1}{j}L^j.
\]
Consequently $\pi_*(A_1 \cdots A_{k + 2})$ is a positive linear combination of products of two ample classes on $X$. By \eqref{mainpos},
\[
    c_1(\pi^*T_X) \cdot A_1 \cdots A_{k + 2}
    = -K_X \cdot \pi_*(A_1 \cdots A_{k + 2}) < 0.
\]
The differential of $\pi$ gives a surjection $T_V \to \pi^*T_X$. Thus $T_V$ restricts to a bundle with a quotient of negative degree on a general curve cut out by large multiples of the $A_i$. Such a bundle cannot be nef.
\end{proof}

\begin{remark}
Replacing $X$ by the threefold $Z$ of Sha and Wang gives unirational examples, again with big anticanonical divisor and no ample polarization for which the tangent bundle is generically nef. The only intersection numbers needed are those in Proposition~\ref{swmixed}.
\end{remark}

\begin{remark}\label{onepolarization}
To rule out a single polarization, it suffices to combine two earlier examples. In an example due to Campana and recorded by Sol\'a Conde and Toma \cite[Example~3.8]{SCT}, the blow-up $S$ of $\PP^2$ at sixteen general points has an ample divisor $B$ with $K_S \cdot B = 1$, the transform of a quintic through the points. Take $\pi \colon V = \PP_S(\OO_S \oplus \OO_S(-mB)) \to S$ as in \cite[p.~1401]{LST}. For $m$ sufficiently large, $-K_V$ is big, $\xi + \pi^*B$ is ample and
\[
    \pi^*K_S \cdot (\xi + \pi^*B)^2 = (m + 2)K_S \cdot B = m + 2.
\]
Thus the quotient $\pi^*T_S$ rules out this polarization. This already contradicts \cite[Conjecture~4.12(2)]{P2}. For \cite[Conjecture~1.2]{P2} we need to exclude every ample polarization, as in Proposition~\ref{bundle}.

This calculation also rules out the extension suggested in \cite[Remark~3.3(2)]{CP}. Indeed, $\pi^*K_S$ is nonpositive on $N_{\mathrm{rat}}(V)$ since a covering family projects to points or to a covering family of rational curves. The ample square above has positive degree against $\pi^*K_S$ and belongs to the dual of the effective divisor cone.
\end{remark}

\section{The two signs of total scalar curvature}\label{signs}

Brown \cite[Question~7.5]{Br} asks whether a compact K\"ahler manifold admitting a Gauduchon metric of positive or negative total Chern scalar curvature admits a K\"ahler metric of the same sign of total scalar curvature. Recall that a Hermitian form $\omega$ on an $n$-fold is Gauduchon if $\partial\bar\partial\omega^{n - 1} = 0$. By Yang \cite[Theorem~1.3]{XY2}, such a metric with positive total Chern scalar curvature exists precisely when $K_V$ is not pseudoeffective. For negative total Chern scalar curvature the corresponding condition is that $-K_V$ is not pseudoeffective.

For the positive sign, Sha and Wang \cite[Theorem~1.2]{SW} give uniruled manifolds on which all K\"ahler metrics have negative total scalar curvature. By Chiose, R\u{a}sdeaconu and \c{S}uvaina \cite[Theorem~B]{CRS}, these manifolds admit balanced metrics of positive total Chern scalar curvature. Every balanced metric is Gauduchon. As uniruledness implies Kodaira dimension $-\infty$, these examples also disprove the implications from (3) to (1) and (2) in \cite[Conjecture~7.4]{Br}. The same argument applies to the rational threefold $X$ by Corollary~\ref{curvature}.

For the other sign we seek a threefold on which the anticanonical divisor has positive degree on ample complete intersections although it is not pseudoeffective.

\begin{proposition}\label{negative}
There is a smooth rational projective threefold $V$ admitting a Gauduchon metric of negative total Chern scalar curvature such that every K\"ahler metric on $V$ has positive total scalar curvature.
\end{proposition}

\begin{proof}
Let $S \subset \PP^3$ be a smooth quintic surface containing a line $L$. For instance, the Fermat quintic contains the line $y_0 + y_1 = y_2 + y_3 = 0$. Write $H$ for the hyperplane class. The two linear forms cutting out $L$ generate its ideal on $S$ after twisting by $H$, so $H - L$ is base point free. Thus $6H - 3L = 3H + 3(H - L)$ is very ample. Take a general smooth irreducible curve $C \in |6H - 3L|$ meeting $L$ transversely. Since $K_S = H$ and $L^2 = -3$ by adjunction, we have
\[
    (H \cdot C,L \cdot C,C^2,g(C)) = (27,15,117,73).
\]

Let $V$ be the blow-up of $\PP^3$ along $C$, with exceptional divisor $E$. With $H$ now denoting the pullback of a hyperplane, we have $H^2(V,\R) = \R H \oplus \R E$. Write $\alpha = xH - yE$ for a nonzero nef class on $V$. A fiber of $E \to C$ and the strict transform of $L$ give $y \geq 0$ and $x \geq 15y$, respectively. Thus $x > 0$. For a second nonzero nef class $\beta = x'H - y'E$, put $t = y/x$ and $t' = y'/x'$. Using $H^2 E = 0$, $HE^2 = -27$ and $E^3 = -\deg N_{C/\PP^3} = -252$, we obtain
\[
    \frac{-K_V \cdot \alpha \cdot \beta}{xx'} = 4 - 27(t + t') + 144tt' \geq \frac{2}{5},
\]
since $0 \leq t,t' \leq 1/15$. Taking $\alpha = \beta = [\omega]$ shows that every K\"ahler metric on $V$ has positive total scalar curvature.

We claim that every effective divisor $aH - bE$ satisfies $a \geq 5b$. It suffices to check prime divisors. For $E$ and the strict transform $5H - E$ of $S$ the inequality is immediate. Any other prime divisor is the strict transform of a surface of degree $a$ having multiplicity $b$ along $C$. Its intersection with $S$ contains $bC$, so taking degrees gives $5a \geq 27b$. This proves the claim. The inequality passes to the pseudoeffective cone and excludes $-K_V = 4H - E$. Yang's theorem now gives the required Gauduchon metric.
\end{proof}

\appendix

\section{The example of Sha and Wang}\label{sw}

Let $M$ be the toric threefold of \cite[Appendix~A]{SW}, with invariant prime divisors $D_0,\ldots,D_5$, and put $H = D_5$. Sha and Wang take four smooth irreducible divisors in $|H|$ whose union has simple normal crossings and which are disjoint from $D_0$. Let $s_1,\ldots,s_4$ be their defining sections. The abelian cover $\pi \colon Z \to M$ is obtained by adjoining the cube roots of $s_i/s_4$ for $1 \leq i \leq 3$ to $\mathbb C(M)$.

\subsection*{A cubic surface fibration}

Put $P = D_2$ and $Q = D_1 + D_5$. The pencil generated by $D_3$ and $D_4$ gives a rational map from $M$ to $\PP^1$. Let
\[
    \mathcal E = \OO_{\PP^1} \oplus \OO_{\PP^1}(-1) \oplus \OO_{\PP^1}(-2)
\]
and let $\sigma$ be the section of $\widehat M = \PP_{\PP^1}(\mathcal E)$ given by the trivial summand. We have
\begin{equation}\label{scrollopen}
    M \setminus \bigl(D_0 \cup (D_3 \cap D_4)\bigr) \simeq \widehat M \setminus \sigma.
\end{equation}
Indeed, use Cox coordinates $r_i$ corresponding to the divisors $D_i$. Since $D_0$ is primitive in $\operatorname{Pic}(M)$, on the left we may set $r_0 = 1$. By \cite[(36)]{SW}, the remaining conditions are $(r_4,r_3) \ne (0,0)$ and $(r_1,r_2) \ne (0,0)$. Modulo $D_0 = Q - 2P$, put $R = H - P$ and $J = H$. By \cite[(37)]{SW}, the degrees of the remaining coordinates are
\[
    \begin{array}{c|ccccc}
        & r_4 & r_3 & r_5 & r_2 & r_1 \\
        \hline
        \deg & R & R & J & J - R & J - 2R
    \end{array}.
\]
This is the quotient description of $\widehat M \setminus \sigma$ with base coordinate $t = [r_4:r_3]$ and fiber coordinates $[r_5:r_2:r_1]$. The classes $R,J$ correspond to the pullback of $\OO_{\PP^1}(1)$ and the tautological class of $\widehat M$, respectively.

The sections $s_i$ thus extend to sections of $\OO_{\widehat M}(1)$, since $\sigma$ has codimension two. The coefficient of $r_5$ in each is nonzero. Indeed, by \cite[(37)]{SW} every other monomial of degree $H$ is divisible by $r_0$, and the branch divisors miss $D_0$. Rescaling, we obtain
\[
    s_i = r_5 + B_i(t)r_2 + A_i(t)r_1
\]
with $B_i$ linear and $A_i$ quadratic. Their zero divisors miss $\sigma$ and still have simple normal crossings. In particular, no four meet. Thus the matrix with rows $(1,B_i,A_i)$ has rank three on every fiber. Its signed maximal minors $\lambda_i$ give an exact sequence on $\PP^1$,
\begin{equation}\label{swmatrix}
    0 \longrightarrow \mathcal E \xrightarrow{(1,B_i,A_i)_{i = 1}^4}
    \OO_{\PP^1}^{\oplus 4} \xrightarrow{(\lambda_1,\ldots,\lambda_4)}
    \OO_{\PP^1}(3) \longrightarrow 0.
\end{equation}
In particular, the only constant relation among the $\lambda_i$, up to scalar, is $\sum_i \lambda_i = 0$.

The four sections embed $\widehat M$ over $\PP^1$ as the family of planes $\sum_i \lambda_i(t)w_i = 0$ in $\PP^1 \times \PP^3$. Pulling back by $w_i = z_i^3$ gives the threefold
\begin{equation}\label{cubicbundle}
    \widehat Z = \left\{(t,z) \in \PP^1 \times \PP^3 \mid \sum_{i = 1}^4 \lambda_i(t)z_i^3 = 0\right\}.
\end{equation}
It is smooth, since locally the cover takes cube roots of the coordinates defining the branches. Each $\lambda_i$ has three simple zeros and no two $\lambda_i$ have a common zero. Indeed, a multiple zero would give a singularity at the corresponding coordinate point. At a common zero the derivative in the base direction would vanish somewhere on the line joining the two coordinate points, where all the derivatives in the fiber directions already vanish.

The preimage of $\sigma$ is the union $\Sigma$ of the $27$ constant sections with $z_1^3 = z_2^3 = z_3^3 = z_4^3$. On the open set in \eqref{scrollopen} the two covers are both the normalization in the extension obtained by adjoining the cube roots of $s_i/s_4$. Hence
\begin{equation}\label{openmodels}
    \widehat Z \setminus \Sigma \simeq Z \setminus \pi^{-1}\bigl(D_0 \cup (D_3 \cap D_4)\bigr).
\end{equation}
On this open set $\pi^*H$ corresponds to $\OO_{\widehat Z}(0,3)$ and $\pi^*(H - P)$ to $\OO_{\widehat Z}(1,0)$.

\begin{proposition}\label{swunirational}
The threefold $Z$ is unirational.
\end{proposition}

\begin{proof}
The generic fiber of \eqref{cubicbundle} is a smooth cubic surface over $\mathbb C(t)$ with the point $[1:1:1:1]$. By Koll\'ar's theorem \cite{Ko} it is unirational over $\mathbb C(t)$. This gives a dominant rational map $\PP^1 \times \PP^2 \dashrightarrow Z$.
\end{proof}

\subsection*{Complete intersections on the cover}

\begin{proposition}\label{swmixed}
Put $F = \pi^*H$. For ample divisors $A,B$ on $Z$ we have $K_Z \cdot A \cdot B > 0$. Moreover,
\[
    N_{\mathrm{ci}}(Z) \cap K_Z^\perp = \R_{\geq 0}[F^2].
\]
\end{proposition}

\begin{proof}
By \cite[(37), (41)]{SW}, $D_0 = Q - 2P$ and the nef cone of $M$ is generated by $P,Q,H$. Write $G$ for the Galois group of $\pi$, of order $27$. By \cite[(24)]{SW}, the inverse image of $D_0$ is the disjoint union of divisors $D'_g$, $g \in G$, each mapping isomorphically onto $D_0$.

By \cite[(31)]{SW}, any nef real divisor class $A$ on $Z$ can be written as
\[
    A = \pi^*(xP + yQ + zH) + \sum_{g \in G} u_g D'_g
\]
with $\sum_g u_g = 0$. Averaging over $G$ shows that $\pi^*(xP + yQ + zH)$ is nef. Since $\pi$ is finite and surjective, $x,y,z \geq 0$, with strict inequalities if $A$ is ample. Let $C_1^g \subset D'_g$ be the lift of the curve $C_1 \subset D_0$ of \cite[Appendix~A.4]{SW}. Its degrees against the pullbacks of $P,Q,H$ are $1,0,0$, respectively. Thus
\[
    A \cdot C_1^g = x - 2u_g \geq 0.
\]
Put $a = x/2 + y$ and $b_g = x/2 - u_g$. Substituting $2P = Q - D_0$ gives
\begin{equation}\label{decomposition}
    A = a\pi^*Q + zF - \sum_{g \in G} b_g D'_g.
\end{equation}
Here $a,z,b_g$ are nonnegative and $\sum_g b_g = 27x/2 \leq 27a$.

Write $a',z',b'_g$ for the corresponding coefficients of a second nef class $B$. By \cite[(30)]{SW}, $K_Z \equiv \pi^*L$ with $L = K_M + (8/3)H$. Substituting $D_0 = Q - 2P$ in the intersection form of \cite[(44)]{SW} gives
\begin{align*}
    L \cdot Q^2 & = L \cdot Q \cdot H = 2/3, \\
    L \cdot H^2 & = L \cdot Q \cdot D_0 = L \cdot H \cdot D_0 = 0, \\
    L \cdot D_0^2 & = 2.
\end{align*}
Since the $D'_g$ are disjoint and $\pi^*D_0 = \sum_g D'_g$, the projection formula gives
\begin{equation}\label{swform}
    K_Z \cdot A \cdot B = 18(aa' + az' + za') + 2\sum_{g \in G} b_g b'_g.
\end{equation}
For ample $A,B$ the first term in \eqref{swform} is positive.

To pass to the closure, expand $A \cdot B$ by \eqref{decomposition}. Since $0 \leq b_g \leq 27a$ and $0 \leq b'_g \leq 27a'$, all coefficients except that of $F^2$ are bounded in absolute value by a fixed multiple of $aa' + az' + za'$. Fixing a norm on $N_1(Z)_{\R}$, we get a constant $c > 0$ independent of $A,B$ such that
\[
    \| A \cdot B - zz' F^2 \| \leq c K_Z \cdot A \cdot B.
\]
By the triangle inequality and continuity, the distance of $\gamma \in N_{\mathrm{ci}}(Z)$ from $\R_{\geq 0}[F^2]$ is at most $c K_Z \cdot \gamma$. Conversely, $F$ is nef, $K_Z \cdot F^2 = 0$ and $F^3 = 27H^3 = 81$ by \cite[(43)]{SW}. Thus $F^2$ is nonzero and belongs to $N_{\mathrm{ci}}(Z)$ by approximation.
\end{proof}

\subsection*{Covering families on the boundary}

The canonical degree of a general member of any covering family of irreducible rational curves on $Z$ is negative. We shall keep this degree equal to $-5$ and let the degree against $F$ tend to infinity. The construction takes place on $\widehat Z$, where bidegrees refer to the two projections in \eqref{cubicbundle}.

\begin{lemma}\label{swchain}
For every $m \geq 1$ there is a very free rational curve of bidegree $(m,m + 5)$ on $\widehat Z$ disjoint from $\Sigma$.
\end{lemma}

\begin{proof}
Fix a primitive cube root of unity $\zeta$. We use the two sections $S,S'$ given by $[1:1:1:1]$ and $[\zeta:1:1:1]$. In each of the three fibers over the zeros of $\lambda_1$, the line
\[
    L = \{[v:u:u:u] \mid [v:u] \in \PP^1\}
\]
joins the two sections and passes through the vertex of the cubic cone. We first choose two of these lines.

Since the cover $\widehat Z \to \widehat M$ is \'etale along $\Sigma$, the normal bundle of either section is
\[
    N_{\sigma/\widehat M} \simeq \OO_{\PP^1}(-1) \oplus \OO_{\PP^1}(-2).
\]
We need the direction of a joining line to have nonzero projection to the second summand at both ends. To see this, put $\mathbf 1 = (1,1,1,1)$ and $e = (1,0,0,0)$. Under the differential of the cubing map, the tangent direction of the line at either end is represented by $e$ modulo $\mathbb C\mathbf 1$. By \eqref{swmatrix}, the first summand of the normal bundle is represented by the vector $(B_i(t))_{i = 1}^4$ modulo $\mathbb C\mathbf 1$. This vector of linear forms is nowhere zero in the quotient, so its projectivization maps $\PP^1$ isomorphically onto a line. It takes the value $[e]$ at most once. We can therefore choose two joining lines $L_1,L_2$ with the required property.

For either joining line $L$ over $t_0$, the normal bundle in $\widehat Z$ is the kernel of
\[
    \OO_L(1)^{\oplus 2} \oplus \OO_L
    \longrightarrow \OO_L(3).
\]
Differentiating \eqref{cubicbundle} in the two directions normal to the line in $\PP^3$ gives constant multiples of $u^2$, at least one nonzero. In a local coordinate at $t_0$ the remaining derivative is $\lambda_1'(t_0)(v^3 - u^3)$. The last polynomial does not vanish at $u = 0$. After a constant change of basis the kernel is therefore
\[
    N_{L/\widehat Z} \simeq \OO_L(1) \oplus \OO_L(-2).
\]
The first summand is vertical. Both sections have nonzero derivative under the projection to the base, so their tangent directions have nonzero projection to $\OO_L(-2)$.

Form a chain of $m$ copies of $S$ and $S'$ taken alternately, inserting a copy of $L_1$ or $L_2$ between consecutive sections, again alternately. The two attaching points on any interior section are distinct. To each end attach a twisted cubic in a general smooth fiber through the point of the end section, choosing different fibers at the two ends. We choose its tangent to have nonzero projection to $\OO(-2)$ in the normal bundle of the section.

To justify this choice, observe that the point of either section in a general smooth fiber lies on none of its $27$ lines. Indeed, the lines on a smooth diagonal cubic are obtained by pairing the four terms of its equation and setting the sum in each pair equal to zero. These give $3 \cdot 3^2 = 27$ lines. A line through the point would require $\lambda_i(t) + \lambda_j(t) = 0$ for some $i \ne j$, which is excluded for general $t$ by \eqref{swmatrix}. Present the cubic surface as the blow-up of the plane at six points. The strict transform of a general line through the image of the point is a twisted cubic $T$ with general tangent there. Write $\OO_T(a)$ for the line bundle of degree $a$ on $T \simeq \PP^1$. Since $T$ has self-intersection one on the fiber, we have a split exact sequence
\[
    0 \longrightarrow \OO_T(1) \longrightarrow N_{T/\widehat Z}
    \longrightarrow \OO_T \longrightarrow 0.
\]

Let $f \colon D \to \widehat Z$ be the resulting map from the abstract nodal chain. It is unramified, since each component is embedded and the two branches at every node have distinct tangents. Several components may have the same image. The normal sheaf $N_f = \mathcal{H}om(\ker(f^*\Omega_{\widehat Z} \to \Omega_D),\OO_D)$ is defined on $D$, so the matching conditions occur only at the nodes of $D$.

We recall the local calculation of Graber, Harris and Starr \cite[Section~2, Lemma~2.6]{GHS}. At a node take local coordinates $x,y,z$ in which the two branches together are given by $xy = z = 0$. A normal vector has coordinates given by the variations of $xy$ and $z$. The first coordinate smooths the node when nonzero. On the $x$-axis the map from the normal bundle of the branch to the restriction of $N_f$ is
\[
    (a,b) \longmapsto (xa,b).
\]
Thus a line subbundle transverse to the direction of the other branch remains a subbundle, and the quotient acquires a simple pole at the node. The fiber of this new quotient there is the one-dimensional space of first-order smoothings of the node.

On each interior component $J$ with attaching points $a,b$, the choice of directions gives
\begin{equation}\label{nodebundle}
    0 \longrightarrow \OO_J(k) \longrightarrow N_f|_J
    \longrightarrow \OO_J(-2)(a + b) \longrightarrow 0,
\end{equation}
where $k = -1$ on a section and $k = 1$ on a joining line. The quotient is trivial. On either end component $T$ the same calculation gives $N_f|_T \simeq \OO_T(1)^{\oplus 2}$, since the horizontal direction changes the quotient $\OO_T$ to $\OO_T(1)$.

Choose a smooth point on each end component and denote the two points by $p,q$. Put $\mathcal N = N_f(-p - q)$. We claim that $h^0(D,\mathcal N) = 1$ and that a nonzero section smooths every node to first order.

Indeed, on each interior component a constant in the quotient of \eqref{nodebundle} determines the smoothing parameters at both nodes, each by a nonzero scalar. Matching these parameters along the chain determines all the constants from the first one. On a section the lift is unique since $H^0(\OO(-1)) = H^1(\OO(-1)) = 0$. On a joining line the two remaining transverse values are then prescribed by the neighboring sections. There is a unique lift with these values, since sections of $\OO(1)$ can be prescribed independently at two points. Finally, $\mathcal N$ is trivial of rank two on either end component, so the value at the attaching point determines the section there. This proves the claim.

There are $m$ sections, $m - 1$ joining lines, two end components and $2m$ nodes. The normalization sequence gives
\[
    \chi(D,\mathcal N) = m + 3(m - 1) + 4 - 2(2m) = 1.
\]
Thus $H^1(D,\mathcal N) = 0$ and in particular $H^1(D,N_f) = 0$. The deformations of the map are unobstructed \cite[Section~2]{GHS}. The section just constructed, viewed in $H^0(D,N_f)$, therefore gives a deformation smoothing all the nodes simultaneously.

Unramifiedness is open, so the general map $g \colon \PP^1 \to \widehat Z$ in this deformation is unramified. The normal sheaves form a vector bundle on the smoothing, as is seen from the same local equations with $xy$ replaced by $xy - s$ at a node, where $s$ is a local parameter on the base. Extending $p,q$ locally over the base, we obtain by semicontinuity $H^1(\PP^1,N_g(-p - q)) = 0$. The tangent bundle sequence gives the same vanishing for $g^*T_{\widehat Z}(-p - q)$, so $g$ is very free. Its bidegree is
\[
    m(1,0) + (m - 1)(0,1) + 2(0,3) = (m,m + 5).
\]
A general deformation misses the $27$ sections, since the evaluation map is smooth along a free curve and these sections have codimension two. An unramified map from $\PP^1$ is birational onto its image by Riemann--Hurwitz.
\end{proof}

\begin{proposition}\label{swray}
For the threefold $Z$ of Sha and Wang one has
\[
    N_{\mathrm{rat}}(Z) \cap N_{\mathrm{ci}}(Z) = \R_{\geq 0}[F^2].
\]
\end{proposition}

\begin{proof}
By Lemma~\ref{swchain} and \eqref{openmodels}, we obtain very free rational curves $\Gamma_m$ on $Z$ disjoint from each $D'_g$. Their classes belong to $N_{\mathrm{rat}}(Z)$. Since $\pi^*(Q - 2P) = \sum_g D'_g$, we have
\begin{align*}
    F \cdot \Gamma_m & = 3(m + 5), \\
    \pi^*P \cdot \Gamma_m & = 3(m + 5) - m = 2m + 15, \\
    \pi^*Q \cdot \Gamma_m & = 4m + 30.
\end{align*}
In particular, \cite[(30), (38)]{SW} give $K_Z \cdot \Gamma_m = -(2m + 15) + 2(m + 5) = -5$. On the other hand, $H^2$ has degrees $2,4,3$ against $P,Q,H$, respectively, by \cite[(43)]{SW}. As $\deg \pi = 27$ and $F|_{D'_g}$ is trivial, comparison on these pullbacks and the $D'_g$, which span $N^1(Z)_{\R}$ by \cite[Corollary~2.7]{SW}, gives
\[
    \lim_{m \to \infty} \frac{27}{m}[\Gamma_m] = [F^2].
\]
The cone $N_{\mathrm{rat}}(Z)$ is closed. Hence it contains $[F^2]$. Conversely, $K_Z$ is nonpositive on $N_{\mathrm{rat}}(Z)$ and nonnegative on $N_{\mathrm{ci}}(Z)$, so Proposition~\ref{swmixed} gives the reverse inclusion.
\end{proof}

\section*{Use of artificial intelligence}

The author used ChatGPT (OpenAI) to help construct the examples, develop the proofs, check the intersection calculations, search the literature and draft and revise the manuscript.

\end{document}